\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{lemma}{Lemma}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\one}{\mathbf 1}
\newcommand{\calT}{\mathcal T}
\newcommand{\cl}{\mathcal C}
\newcommand{\co}{\mathsf C}
\newcommand{\mk}{\mathsf M}
\newcommand{\un}{\mathsf U}
\newcommand{\prl}{\mathsf P}
\newcommand{\yu}{\mathsf Y}
\newcommand{\res}[2]{#1\vert_{#2}}
\hypersetup{
  pdftitle={Counterexamples to Aldous's group-elimination conjecture},
  pdfauthor={Formal Phylogenetics},
  pdfsubject={Exchangeability and deletion of clades in random rooted binary trees},
  pdfkeywords={Cladogram, group elimination, sampling consistency, Markov branching, cherries}
}

\title[Group elimination for random cladograms]{Counterexamples to Aldous's\\group-elimination conjecture}
\author{Formal Phylogenetics}
\date{}

\begin{document}
\begin{abstract}
In 1996 Aldous conjectured that only the Yule, uniform and
comb families of exchangeable random rooted binary trees
satisfy group elimination. Under this rule, conditional on
a prescribed set of leaves forming a clade, the tree on
the remaining labels has the law of a fresh draw on those
labels. We give a counterexample that assigns positive
probability to every labelled tree.

Weight each tree by the number of leaf pairs separated by
its root. Summing these weights over all ways to graft back
the deleted clade gives a constant multiple of the same
weight on the smaller tree.

As an extension, we prove Aldous's classification under
Markov branching. Given the root partition, the subtrees
then follow the original law independently. Allowing them
to follow a different common sampling-consistent law admits
exactly two further families, the weighted law and one
obtained from a marked random order.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

Fix a group of species before drawing a random evolutionary
tree. If the group forms a clade, does knowing this tell us
anything about the relationships among the other species?

A \emph{cladogram} on a finite nonempty set $X$ is a rooted
binary tree whose leaves carry the labels in $X$, each once.
The children are unordered. There are no edge lengths or
ranks. Write $\calT_X$ for the set of these trees. The leaves
below a vertex form a \emph{clade}. Write $\cl(t)$ for the
clades of $t$, including the singletons and $X$. Restriction
to $\varnothing\ne S\subseteq X$ keeps the leaves in $S$
and suppresses vertices with only one remaining child.
The one-leaf tree is deterministic.

Let $T_X$ have law $p_X$ on $\calT_X$. A family $p$ is
\emph{exchangeable} if relabelling by any bijection carries
one law to the other. For a prescribed $\varnothing\ne
C\subsetneq X$, put $S=X\setminus C$. Under \emph{group
elimination}, $C$ has positive probability of being a clade
and
\begin{equation}\label{eq:ge}
 \Pp\{\res{T_X}{S}=t\mid C\in\cl(T_X)\}=p_S(t)
 \qquad(t\in\calT_S).
\end{equation}
Thus the entire labelled tree on $S$ has the law of a fresh
draw on $S$. Choosing a clade after seeing the tree would
give a different experiment.

In 1996 Aldous~\cite[\S3, pp.~8--9, Conjecture~2]{A96}
conjectured that only the Yule, uniform and comb families
are exchangeable and satisfy group elimination. He takes a final segment of the
labels as the group. Exchangeability makes this equivalent
to prescribing any set of that size. We include singleton
deletions, as Aldous allows. Iterating them gives
\emph{sampling consistency}, meaning that $\res{T_X}{S}$
has law $p_S$ for every nonempty $S\subseteq X$.

\subsection{The answer}

There are other laws, even if every tree must have positive
probability. A tree whose root separates $a$ leaves from
$b$ leaves has $ab$ pairs with the root as their most
recent common ancestor. Weight a uniform tree by this number.

\begin{mainanswer}\label{thm:main}
For $n=|X|\ge2$ and $t\in\calT_X$ with root sizes $a,b$, put
\begin{equation}\label{eq:product}
             \prl_X(t)=\frac{8ab}{2^n n!}.
\end{equation}
This gives an exchangeable, sampling-consistent family with
group elimination. It assigns positive probability to every
cladogram, differs from each family in Aldous's list and fails
Markov branching.
\end{mainanswer}

The difference is visible on four leaves. Write $(A,B)$ for
the tree formed by joining $A$ and $B$ at a new root, and use
a label to denote its one-leaf tree. The probability of
$((1,2),(3,4))$ is $1/12$ under \eqref{eq:product} and
$0$, $1/15$ and $1/9$ under the comb, uniform and Yule laws,
respectively. Thus the deletion rule admits a law outside
Aldous's list. In fact, given the clade, the tree inside it
is uniform and independent of the tree left outside. Only
the outside tree retains the root weighting.

\subsection{Extensions}

What extra assumption recovers Aldous's list? In the
section following his conjecture, Aldous~\cite[\S4]{A96}
describes \emph{Markov branching}.
Given the sets of labels at the root split, the two subtrees
are independent draws from the same family as the original
tree. The counterexample fails this condition in a specific
way. Its children are independent given their label sets,
but each has the uniform law.

This distinction gives two classifications. Under Markov
branching, Aldous's list is exact (Theorem~\ref{thm:markov}).
If the independent children can use a different common
sampling-consistent family, the only extra laws are $\prl$
and a second counterexample $\mk$ (Theorem~\ref{thm:children}).

To draw from $\mk$, put the labels and a marker in uniform
random order. Read from each end towards the marker, forming
a comb by attaching each successive leaf above the current
root. Join the combs, using just the occupied side if the
marker is at an end. Theorem~\ref{thm:marked} proves
group elimination for this law. Given the root partition,
its children are independent uniform combs.

In both classifications it suffices to test pairs. A pair
that forms a clade is a \emph{cherry}, two leaves with the
same parent. Call~\eqref{eq:ge} for $|C|=2$ \emph{pair
elimination}. The table gives the possibilities among
exchangeable, sampling-consistent families. Independence
of the children is conditional on the root partition. Write
$\co$, $\un$ and $\yu$ for the comb, uniform and Yule laws.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llcc@{}}
\hline
Restriction on the family & Laws & Cutoff & Theorem\\
\hline
Tree mass depends only on root sizes & $\un,\prl$ & $7$ & \ref{thm:root}\\
Root children are combs & $\co,\mk$ & $7$ & \ref{thm:bicomb}\\
Markov branching & $\co,\un,\yu$ & $8$ & \ref{thm:markov}\\
Independent children with a common law
  & $\co,\mk,\un,\prl,\yu$ & $8$ & \ref{thm:children}\\
Bounded mean number of cherries & $\co,\mk$ & all sizes & \ref{thm:growth}\\
\hline
\end{tabular}
\end{center}

The family is defined at all sizes. A cutoff $N_0$ means
that for every $N\ge N_0$, tests through $N$ leaves force
agreement with a listed law \emph{through $N$}. Each cutoff
is sharp. The last row concerns pair elimination at every size.
Except for $\co$ and $\mk$, every such family has at least
logarithmic growth in the mean number of cherries.

Without a restriction on the children, pair tests through
eight leaves can miss a bias from deleting a prescribed
four-leaf clade at that size (Theorem~\ref{thm:finite}).
Whether pair elimination at \emph{every} size implies group
elimination remains open. Testing every even group size
does suffice (Theorem~\ref{thm:even}).

\subsection{Prior work}

Aldous~\cite[\S\S3--4]{A96} identified the classical examples
and exhibited failure of group elimination for the symmetric
binary trie. McKenzie~\cite[abstract]{McK} proved the positive
cases. Zhu, Degnan and Steel~\cite[\S\S3 and~7]{ZDS} used the
labelled complement in their study of clade probabilities
and discussed the conjecture.

Aldous's decomposition of the Brownian continuum random tree
\cite[Theorem~2 and Corollary~3]{A94}, together with its
sampling law~\cite[p.~34]{A91}, gives a continuous realization
of~\eqref{eq:product}. Fuchs and Steel~\cite[Theorem~1]{FS}
study the probability that the root is the most recent common
ancestor of a sample. The marked order mixes a special case
of the multinomial tree model of Hollering and Sullivant
\cite[\S3.2]{HS}. Their Definition~5.3 and proof of Lemma~5.4
give the bicomb terminology and the forbidden restriction
used in Section~\ref{sec:bicombs}. The question here is
which of these laws survive conditioning on a clade.

Ford~\cite[Proposition~41]{Ford} and McCullagh, Pitman and
Winkel~\cite[Proposition~1]{MPW} give recursions for consistent
splitting rules. McCullagh, Pitman and Winkel~\cite[Theorem~2]{MPW}
classify binary Markov models with a Gibbs product form.
Theorem~\ref{thm:markov} allows arbitrary consistent splitting
rules and imposes pair elimination. McKenzie and Steel~\cite{MS}
give cherry distributions for the uniform and Yule models.
Our bounds on the number of cherries assume only
exchangeability, sampling consistency and pair elimination.

\subsection{Proof strategy}

Fix the tree on the surviving labels and graft back the
deleted clade. Attaching it to either root subtree changes
the root weight by an amount that depends on the chosen
side. There is one more attachment, above the root. Its
weight cancels the unwanted dependence on the split. The
sum over all attachments is proportional to the original
weight. For a marked order the corresponding count comes
from inserting a block at an end.

For the classifications, deleting one leaf relates successive
sample sizes. Deleting a prescribed cherry gives a relation
two sizes apart. Together they restrict the probabilities on
four leaves and propagate them to larger samples. Under
Markov branching an extra possibility survives until size
eight. Allowing a different child law costs one leaf when
passing a test from parent to child. The parent equations
exclude the extra possibility even then.

For unrestricted families we use the smallest clade that
contains a given pair. Its exterior can have a known law
even when its two subtrees are dependent. This permits
bounds on cherry counts. To separate finite deletion tests
we instead perturb the Yule law on eight leaves and extend
the perturbation consistently to all sample sizes.

\section{Proof of the main theorem}\label{sec:main}

For a prescribed clade, we compute the joint mass of an
interior tree and a surviving tree. The difficulty is that
the root of the surviving tree need not have been the root
before deletion. Keeping track of this possibility gives
both the normalization and the conditional law.

\subsection{Counting extensions}

The clades of a tree determine it, since the children of
each nonsingleton clade are its maximal proper subclades.
Under restriction, the clades become their distinct nonempty
intersections with the surviving label set.

Put $D_0=1$ and $D_k=1\cdot3\cdots(2k-1)$ for $k\ge1$.
Fix a tree $t$ on $S$ and a tree $h$ on $C$, where $S,C$ are
disjoint and nonempty. Put $s=|S|$, $c=|C|$ and $n=s+c$.

\begin{lemma}\label{lem:graft}
The trees on $S\cup C$ in which $C$ is a clade and the
restrictions to $S,C$ are respectively $t,h$ correspond
bijectively to the $2s-1$ vertices of $t$.
\end{lemma}

\begin{proof}
At a chosen vertex, replace the subtree there by its join with
$h$. Choosing the root makes a new root. In the inverse direction
the parent of the clade $C$ has a unique other child. Removing
$h$ and suppressing the parent leaves this child as the chosen
vertex. A binary tree on $s$ leaves has $s-1$ internal vertices.
\end{proof}

Taking $c=1$ gives $|\calT_X|=D_{n-1}$ by induction.
In particular the uniform law $\un$, also called PDA, gives mass
$1/D_{n-1}$ to every tree. The lemma gives group elimination for
$\un$ directly, since the number of extensions of $t$ with $C$
a clade is $(2s-1)D_{c-1}$.

\subsection{Summing the root products}

Consider the weights \eqref{eq:product}, with weight one for a
singleton. For $s\ge2$ let $i,j$ be the root sizes of $t$.
The vertices of the $i$-leaf child give $2i-1$ sites for $h$,
each producing root product $(i+c)j$. Similarly there are
$2j-1$ sites with product $i(j+c)$. The remaining site gives
product $sc$. Thus the sum is
\begin{equation}\label{eq:graftsum}
 (2i-1)(i+c)j+(2j-1)i(j+c)+sc=2(s+2c-1)ij.
\end{equation}
The last term on the left cancels the part of the first two
terms that would depend on the split other than through $ij$.

Consequently, for each fixed $h,t$, the sum of weights in
Lemma~\ref{lem:graft} is
\begin{equation}\label{eq:factor}
 \frac{(s+2c-1)s!}{2^{c-1}(s+c)!}\,\prl_S(t).
\end{equation}
When $s=1$ the sole extension has root product $c$, giving
the same formula. For $c=1$ the prefactor is one. Summing over
$t$ and inducting from the one-leaf tree proves normalization,
and the same identity gives sampling consistency. The weights
are positive and invariant under relabelling.

Summing \eqref{eq:factor} over $h,t$ gives
\begin{equation}\label{eq:rate}
 \Pp_{\prl}\{C\in\cl(T_X)\}
   =\frac{D_{c-1}(s+2c-1)s!}{2^{c-1}(s+c)!}.
\end{equation}
Dividing \eqref{eq:factor} by \eqref{eq:rate} gives the
conditional joint law $\un_C\otimes\prl_S$ of the interior and
the exterior. In particular the latter has law $\prl_S$, as
required by \eqref{eq:ge}.

\subsection{Distinguishing the laws}

A \emph{comb} is a tree in which every internal vertex has a
leaf child. The law $\co_X$ is uniform on labelled combs.
The Yule law $\yu$ has independent Yule children given their
label sets. The probability of a particular unordered root
partition into sets of sizes $i,j$ is
\begin{equation}\label{eq:Y}
        Y(i,j)=\frac{2}{(i+j-1)\binom{i+j}{i}}.
\end{equation}
Equivalently, orient the children randomly, choose the size of
the first uniformly from $1,\ldots,i+j-1$ and its labels
uniformly given its size, and then forget the orientation.

For the prescribed balanced quartet $((1,2),(3,4))$, the comb
probability vanishes, the uniform probability is $1/D_3$ and
the Yule probability is $Y(2,2)$. Equation~\eqref{eq:product}
gives $1/12$, distinct from each. Given any root partition
under $\prl$, all pairs of subtrees have equal weight, so the
children are independent and uniform. At a split of sizes $1,4$
the larger child therefore differs in law from $\prl$ on four
leaves. This proves the main theorem.

\subsection{A sampling interpretation}

Take a uniform tree and independently mark a uniform unordered
pair of distinct leaves. Keep the tree if the pair has the root
as its most recent common ancestor, and erase the marks. The
retention probability given the tree is $ab/\binom n2$. Since
\[
  \frac{1}{D_{n-1}}\frac{ab}{\binom n2}
     =\frac{2^{n-2}(n-2)!}{D_{n-1}}\prl_X(t),
\]
the conditional tree law is $\prl_X$ and the prefactor is the
unconditional retention probability. For the probability that the
sample ancestor is the root in beta-splitting models see \cite[Theorem~1]{FS}.
It is important here that a fresh pair is used and its identity
is forgotten. Conditioning on the separation of a given pair
and retaining the labels would distinguish those leaves.

\section{Combs joined at a marker}\label{sec:marked}

Can the conditional tree inside a prescribed clade be a comb
while the exterior has a different law? The construction
below replaces the grafting calculation by a count of orders.
The end from which we read an order determines which groups
form clades.

Read a list of distinct labels from left to right. Start with
the first leaf and successively join the next leaf above the
current root. This gives a comb. A uniform list gives $\co$,
since each comb with at least two leaves has exactly the two
readings obtained by interchanging its bottom leaves.
Restriction erases labels from the list. A prescribed proper
nonsingleton clade is exactly an initial block, so its deletion
leaves a uniform order on the other leaves.

For the law $\mk_X$, take a uniform permutation of $X$ and one
marker $*$. Read from each end towards the marker and join the
resulting combs. If one side is empty, use just the other comb.
For example,
\[
   1\,2\,3\,{*}\,4\,5\,6\,7
   \quad\longmapsto\quad
   \bigl(((1,2),3),(((7,6),5),4)\bigr).
\]
Call a tree whose root children are combs a \emph{bicomb},
including combs and the one-leaf tree by convention.

\begin{extension}\label{thm:marked}
The family $\mk$ is exchangeable, sampling consistent and
satisfies group elimination. For $2\le c<n$, a prescribed
$c$-set is a clade with probability $2/\binom{n+1}{c}$.
Given this event, the interior and exterior are independent
with laws $\co_C$ and $\mk_S$. The family is distinct from
$\co,\un,\yu,\prl$ and fails Markov branching.
\end{extension}

\begin{proof}
Restriction again erases labels, this time preserving the marker.
This gives exchangeability and sampling consistency. Fix the
entire surviving marked order. Each of the $c!\binom{n+1}{c}$
extensions is equally likely. For $C$ to be a clade it must
fill the first $c$ or the last $c$ positions. Indeed, a proper
nonsingleton clade lies on one arm and is an initial block as
read from that end. The same description holds when the marker
is at an end. These alternatives are disjoint and each permits
$c!$ orders, giving the claimed conditional probability for
every surviving order. Reading the block from its own end gives
a uniform comb independently of the surviving order.

The probability of the specified balanced quartet is
$2(2!)^2/5!=1/15$. This separates $\mk$ from $\co,\yu,\prl$.
The tree
\begin{equation}\label{eq:giraffe}
             (5,((1,2),(3,4)))
\end{equation}
is impossible for a bicomb and has probability $1/105$ under
$\un$. A specified root split of sizes $1,4$ has positive
probability under $\mk$ but its larger child is necessarily a
comb. Thus it cannot have law $\mk$.
\end{proof}

For later use, write $V_{\co}(i,j)$ for the probability of a
prescribed root partition under $\co$. It is one for $i=j=1$,
is $1/(i+j)$ when $\min(i,j)=1<i+j-1$, and vanishes otherwise.
For $\mk$ the corresponding probability is
\begin{equation}\label{eq:markedroot}
 V_{\mk}(i,j)=\frac{2i!j!+2(i+j)!\,V_{\co}(i,j)}{(i+j+1)!}.
\end{equation}
The first term counts orders with the marker between the parts.
The second counts orders with the marker at an end. In either
case the subtrees given the partition are independent uniform
combs.

One can generate the order by sorting independent uniform points
in $[0,1]$, including a point for the marker. Conditional on the
marker position $x$, the labels choose the arms independently
with probabilities $x,1-x$ and are uniformly ordered within arms.
This identifies $\mk$ as the uniform mixture over $x$ of the
two-arm construction in \cite[\S3.2]{HS}.

\section{Laws weighted by the root sizes}\label{sec:root}

Both $\un$ and $\prl$ assign equal mass to any two trees
with the same root sizes. To find out whether there are other
such laws, we apply the grafting count first to a singleton
and then to a pair. The resulting equations involve only
the sizes at the root.

For every exchangeable sampling-consistent family, each
specified comb has positive
probability. Indeed every tree on at least $2^{m-1}$ leaves
contains a restriction to an $m$-leaf comb. Retain one leaf in
a smaller child and find an $(m-1)$-leaf comb in the larger
child by induction. Apply this to a tree of positive mass and
use consistency and exchangeability. In particular each prescribed
nonempty subset has positive probability of being a clade, by
placing its leaves first in a comb order.

\begin{extension}\label{thm:root}
Suppose the mass of each tree depends only on its root sizes
and the family is sampling consistent. For $N\ge7$, pair
elimination through $N$ forces agreement through $N$ with
$\un$ or $\prl$. Hence on this class pair elimination and group
elimination are equivalent. The cutoff is sharp even with full
support and with all group sizes tested.
\end{extension}

\subsection{Equations for tree masses}

Let $F(i,j)$ denote the mass of a single labelled tree, so that
$F(i,j)=F(j,i)$ and $F(1,1)=1$. Put $s=i+j$ and
\[
 J_c(i,j)=(2i-1)F(i+c,j)+(2j-1)F(i,j+c)+F(c,s).
\]
By Lemma~\ref{lem:graft} this sums the masses of extensions for
a fixed interior tree on $c$ leaves. Thus
\begin{equation}\label{eq:rootdown}
  F(i,j)=J_1(i,j).
\end{equation}
For $c=2$ there is just one interior tree. Pair elimination makes
$J_2(i,j)$ proportional to $F(i,j)$ along each row $i+j=s$.
We use only
\begin{equation}\label{eq:rootcontrast}
  H_s=J_2(2,s-2)F(1,s-1)-J_2(1,s-1)F(2,s-2)=0
  \quad(4\le s\le N-2).
\end{equation}

\subsection{Determination of the initial rows}

Put $u=F(2,2)$ and $z=F(1,5)$. To reproduce the elimination,
start each row $n$ with a variable $f_1$ and successively form
$f_i=F(i,n-i)$ by
\[
  (2i-1)f_{i+1}=F(i,n-1-i)-(2n-3-2i)f_i-f_1.
\]
Stop at the middle, imposing symmetry. For example,
$F(1,2)=1/3$, $F(1,3)=(1-3u)/12$,
$F(1,4)=(1-5u)/70$ and $F(2,3)=(75u-1)/420$.
Continuing to row seven gives
\begin{align*}
 2520 H_4 &=45u^2+10080uz-142u-11760z+21,\\
 436590 H_5 &=765u^2+90720uz-573u-39312z+70.
\end{align*}
Both right sides are linear in $z$. Their resultant in $z$ is
\[
             336(12u-1)(15u-1)(60u+7).
\]
Since $u\ge0$, it agrees with the value for $\prl$ or $\un$.
The displayed initial entries give agreement through size five.

\subsection{Propagation}

Compare with the selected model $F'$ and suppose there is agreement
below size $n$, where $6\le n\le N$. Write $d_i=F(i,n-i)-F'(i,n-i)$.
Subtracting the row recursions gives
\[
 d_2=-(2n-4)d_1,\qquad
 d_3=\frac{(2n-7)(2n-4)-1}{3}d_1,\qquad
 d_4=-\frac{d_1+(2n-9)d_3}{5}.
\]
If $d_1>0$, the differences of $J_2$ at $(1,n-3)$ and $(2,n-4)$
are, respectively,
\[
           d_3-3d_1>0,\qquad (2n-8)d_2+3d_4<0.
\]
This contradicts \eqref{eq:rootcontrast} for the two families,
since the factors from row $n-2$ agree and are strictly positive.
Changing signs rules out $d_1<0$. Hence $d_1=0$, and the row
recursion gives agreement everywhere.

\subsection{Sharpness and a continuous representation}

Give each leaf an independent choice of side with probabilities
$x,1-x$. Draw independent uniform trees on the occupied sides
and join them if both are present. The resulting family is
consistent by restriction. Its tree mass at $a+b=n$ is
\begin{equation}\label{eq:Fx}
 F_x(a,b)=\frac{x^a(1-x)^b+x^b(1-x)^a}{D_{a-1}D_{b-1}}
          +\frac{x^n+(1-x)^n}{D_{n-1}}.
\end{equation}
Choose $x=5/16$ with probability $31744/99935$ and $x=0$
otherwise. Substitution in \eqref{eq:Fx} gives $u=63/790$ and
$H_4=0$. This full-support law differs from both candidates.
For at most three survivors the conditional distribution is
forced by exchangeability. For four survivors the labelled trees
fall into just the comb and balanced orbits. Consequently $H_4=0$
suffices for the sole remaining nonsingleton test through six
leaves. The classification forces a failed pair test at seven.
This proves Theorem~\ref{thm:root}.

A different mixing law explains the connection to the Brownian
continuum random tree. If $x$ has the beta distribution with
parameters $1/2,1/2$, then
$\E[x^a(1-x)^b]=D_aD_b/(2^n n!)$.
Integrating \eqref{eq:Fx} gives
\[
       \frac{2\big((2a-1)(2b-1)+2n-1\big)}{2^n n!}
       =\frac{8ab}{2^n n!}.
\]
In Aldous's decomposition at the common ancestor of two sampled
leaves \cite[Theorem~2 and Corollary~3]{A94}, discard the
component towards the root. The Dirichlet branch masses give
precisely this beta law for the normalized proportion on one
remaining side. The rescaled subtrees are independent Brownian
trees, and fresh samples within them give uniform cladograms
\cite[p.~34, equation~(13)]{A91}. This yields $\prl$ by sampling
from the retained mass.

\section{Laws supported on bicombs}\label{sec:bicombs}

Throughout this section the family is exchangeable and
sampling consistent. For a tree made of two combs, the sizes
of the two arms determine the shape. We ask how much of
their distribution can be recovered by observing just whether
both arms still have at least two leaves after a prescribed
cherry is deleted.

Call a root \emph{branching} if both its children have at least
two leaves. For a tree on $n$ leaves write $B_n$ for this event,
and put $b_n=\Pp(B_n)$. Let $g$ be the probability of the
particular labelled tree \eqref{eq:giraffe}, called a giraffe
in \cite{HS}.

\begin{lemma}[{\cite[proof of Lemma~5.4]{HS}}]\label{lem:giraffe}
An exchangeable sampling-consistent family is supported on
bicombs if and only if $g=0$.
\end{lemma}

\begin{proof}
Restrictions of bicombs are bicombs. Conversely, a tree outside
this class has a root child that is not a comb. Inside that child
some vertex has two nonsingleton children. Retain two leaves
from each of those and one leaf on the other side of the original
root. This gives a giraffe. Consistency and exchangeability give
$g>0$ if the original tree has positive mass.
\end{proof}

For a fixed pair $C$, let $B_{n-2}'$ be the event that the
restriction off $C$ has a branching root. Consider the error
\[
  e_n=\Pp\{C\in\cl(T_X), B_{n-2}'\}
       -\Pp\{C\in\cl(T_X)\}\,b_{n-2},
  \qquad D'_n=\binom n2 e_n .
\]
By exchangeability this is independent of the particular pair.

\begin{extension}\label{thm:bicomb}
Suppose an exchangeable sampling-consistent family has $g=0$.
For $N\ge7$, the equations $e_n=0$ for $6\le n\le N$ force
agreement through $N$ with $\co$ or $\mk$. Thus even this single
root event at each size characterizes group elimination on
bicombs. The cutoff is sharp even for tests of all group sizes.
\end{extension}

The same calculation bounds the error in the four-leaf law
when the tests are approximate. We keep exchangeability,
sampling consistency and $g=0$.

\begin{extension}\label{thm:stable}
Under the same support and consistency assumptions, if
$|15e_6|,|21e_7|\le\varepsilon$, then
\[
        \min\{b_4,|b_4-1/5|\}\le9\varepsilon.
\]
\end{extension}

\subsection{Sampling the root sizes}

Let $u_{n,i}$ be the expected number of root children of size
$i$ on $B_n$, counting zero off $B_n$ and both children in a tie.
Thus $u_{n,i}=u_{n,n-i}$ for $2\le i\le n-2$ and
$\sum_i u_{n,i}=2b_n$. These data determine the law. On $B_n$
a split size determines the unlabelled shape, and off $B_n$ the
tree is a comb. Exchangeability fixes the law within each shape.

Deleting a uniform leaf gives the identities
\begin{align}
 n(b_n-b_{n-1})&=2u_{n,2} &&(n\ge4),\label{eq:loss}\\
 n u_{n-1,i}&=(i+1)u_{n,i+1}+(n-i)u_{n,i}
      &&(2\le i\le n-3).\label{eq:side}
\end{align}
A branching root ceases to branch precisely when a leaf is
removed from a side of size two. In \eqref{eq:side} the removed
leaf is either in the child being counted or in its sibling.

For $n\ge6$ the mean number of cherries is $1+b_n$. On $B_n$
deleting a cherry leaves a branching root exactly when the
side containing it has at least four leaves. A comb never gives
such a survivor. Summing over possible pairs therefore gives
\begin{equation}\label{eq:residual}
        D'_n=2b_n-u_{n,2}-u_{n,3}-(1+b_n)b_{n-2}.
\end{equation}

\subsection{The quartet and its error bound}

Write $x=b_4$, $a=u_{6,2}$. Equations \eqref{eq:loss} and
\eqref{eq:side} give
\[
 u_{4,2}=2x,\quad b_5=u_{5,2}=5x/3,\quad
 b_6=(5x+a)/3,\quad b_7=7(4a+5x)/30.
\]
Use $3u_{6,3}=6u_{5,2}-4a$ and
$u_{7,2}+u_{7,3}=b_7$ in \eqref{eq:residual} to obtain
\begin{align*}
  3D'_6&=(3-x)a-5x^2-3x,\\
 90D'_7&=28(3-5x)a-175x^2-45x.
\end{align*}
Eliminating $a$ gives
\begin{equation}\label{eq:biidentity}
 x(5x-1)(35x+39)=28(3-5x)D'_6-30(3-x)D'_7.
\end{equation}
For exact tests $x=0$ or $1/5$, the respective values for $\co$
and $\mk$. Here $x$ is the probability of the balanced
\emph{shape}. Its three labellings each have probability
$1/15$ under $\mk$. Under the hypotheses of
Theorem~\ref{thm:stable},
$0\le x\le1$ gives $195x|x-1/5|\le174\varepsilon$.
At least one of $x,|x-1/5|$ is at least $1/10$, proving the bound.

\subsection{Recovering the laws}

Eliminate $u_{n,2}$ and $u_{n,3}$ from \eqref{eq:residual}
using \eqref{eq:loss} and \eqref{eq:side}. For $n\ge6$ this gives
\begin{align*}
  \bigl(12-6b_{n-2}+n(n-5)\bigr)b_n
   &=6D'_n+6b_{n-2}+n(n-5)b_{n-1}\\
   &\hspace{2em}+2n u_{n-1,2}.
\end{align*}
The coefficient on the left is positive. Thus the quartet
probability and the errors determine $b_n$ successively.
Equation~\eqref{eq:loss} recovers $u_{n,2}$ and
\eqref{eq:side} the rest of the row. For zero errors the family
must agree with the corresponding example.

\subsection{A consistent family at the cutoff}

With probability $8/25$ give the leaves independent fair choices
of arm and use uniform combs on the occupied arms. Otherwise
use a single uniform comb. The resulting family is consistent.
The binomial distribution of arm sizes gives $x=3/25$,
$b_6=1/4$ and $a=3/20$. Hence $D'_6=0$ and $D'_7=3/125$.
Through six leaves the only nonsingleton test with more than
three survivors is the pair test with four survivors. There
$B'_4$ distinguishes the two shape orbits, so $e_6=0$ suffices
for the whole conditional law. At seven leaves
$e_7=1/875$. This proves sharpness in Theorem~\ref{thm:bicomb}.

\section{Markov branching}\label{sec:markov}

Under Markov branching we can test elimination at the
surviving root. The resulting equations admit a spurious
four-leaf law until we reach eight leaves. The obstruction
is genuine, since that law extends to a consistent family
passing every group test through seven leaves.

Throughout this section the Markov branching family is exchangeable
and sampling consistent. Write $V_{ij}$ for the probability
of a particular unordered partition of the labels at the root,
with parts of sizes $i,j$. For trees $t_I,t_J$ on these parts
the probability of their join is $V_{ij}p_I(t_I)p_J(t_J)$.
This equation includes partitions of probability zero.

\begin{extension}\label{thm:markov}
For an exchangeable sampling-consistent Markov branching family
and $N\ge8$, pair elimination through $N$ is equivalent to
agreement through $N$ with $\co$, $\un$ or $\yu$. The cutoff is
sharp even with full support. An infinite family in this class
assigns positive mass to every tree, satisfies group elimination
through seven leaves and fails pair elimination at eight.
\end{extension}

\subsection{Consistent splitting probabilities}

The sampling equation of McCullagh, Pitman and Winkel
\cite[Proposition~1]{MPW} is
\[
        V_{i+1,j}+V_{i,j+1}=(1-V_{1,i+j})V_{ij}.
\]
Indeed the extra leaf goes on either side of the observed split
or forms a root child by itself. Conversely the equation implies
consistency by induction on the surviving tree.

To remove the factor on the right, put $Z_2=1$,
$Z_n=Z_{n-1}/(1-V_{1,n-1})$ for $n>2$ and
$Q_{ij}=Z_{i+j}V_{ij}$. The denominators are positive since
the $n$ possible singleton splits are disjoint for $n>2$. Thus
\begin{equation}\label{eq:pascal}
 Q_{11}=1,\qquad Q_{ij}=Q_{ji}\ge0,\qquad
 Q_{ij}=Q_{i+1,j}+Q_{i,j+1},\qquad
 Z_n=\sum_{k=1}^{n-1}Q_{1k}.
\end{equation}
Conversely, any such array defines a consistent Markov branching
family. The sum of weights over root partitions is
$\sum_{i=1}^{n-1}\binom{n-1}{i-1}Q_{i,n-i}$, counting the side
containing a fixed leaf. By Pascal's identity its increment from
$n$ to $n+1$ is $Q_{1n}$. It therefore equals $Z_n$, and dividing
by $Z_n$ gives normalized probabilities satisfying the sampling
equation. Recursion on tree size constructs the law.

\subsection{A test at the surviving root}

Write $R_s(c)$ for the probability that $c$ prescribed leaves form
a clade in the presence of $s$ other leaves. By splitting at the
root and counting the $h$ other leaves on the side of the clade,
\begin{equation}\label{eq:R}
 R_0(c)=1,\qquad
 R_s(c)=\sum_{h=0}^{s-1}\binom sh V_{c+h,s-h}R_h(c).
\end{equation}

\begin{lemma}\label{lem:roottest}
For fixed $c$, elimination of $c$-sets through $N$ is equivalent
to the identities, for $s=i+j$ and $c+s\le N$,
\begin{equation}\label{eq:E}
  V_{c,s}V_{ij}+V_{c+i,j}R_i(c)+V_{i,c+j}R_j(c)
             =R_s(c)V_{ij}.
\end{equation}
\end{lemma}

\begin{proof}
Require the survivor to have a particular root partition.
The prescribed clade is a root child, lies on the first side
of this partition or lies on the second. These give respectively
the terms on the left. Conversely prescribe the entire surviving
tree. For one survivor the assertion is automatic. Otherwise
induct on $s$. In either case where the clade lies within a
side, use the induction hypothesis there. All terms then acquire
the same factor, the product of the probabilities of the prescribed
subtrees. This proves the full joint probability identity.
Positivity follows from Section~\ref{sec:root}.
\end{proof}

For $\yu$ the clade probability is
\begin{equation}\label{eq:yrate}
        R_s^{\yu}(c)=\frac{2(s+c)}{c(c+1)\binom{s+c}c}
             \qquad(s\ge1).
\end{equation}
For a direct verification, at $s=1$ this is $Y(c,1)$. With
$n=s+c$, substitution into the left of \eqref{eq:E} and division
by its proposed right side gives
\[
       \frac{c(c+1)+(c+i)(s-1)+(c+j)(s-1)}{n(n-1)}=1.
\]
Summing over survivor splits identifies the proposed rate by
\eqref{eq:R}, inductively. This proves group elimination for
$\yu$, including consistency at $c=1$. The laws $\co,\un$ are
Markov branching by their constructions and satisfy elimination
by Sections~\ref{sec:main} and~\ref{sec:marked}.

\subsection{Restricting the quartet}

Abbreviate $R_i=R_i(2)$. For $s=i+j$ put
\[
   A_{ij}=Q_{i+2,j}R_i+Q_{i,j+2}R_j,\qquad
   T_{ij}=A_{ij}Q_{1,s-1}-A_{1,s-1}Q_{ij}.
\]
By \eqref{eq:E} with $c=2$, $A_{ij}$ is a common multiple of
$Q_{ij}$ along a row. Hence $T_{ij}=0$. Write
\[
                  u=Q_{22},\qquad v=Q_{33},\qquad w=Q_{44}.
\]
These and $Q_{11}$ determine all entries through size eight.
Indeed, $Q_{i,i+1}=Q_{ii}/2$, and for $j>i+1$ use
$Q_{ij}=Q_{i,j-1}-Q_{i+1,j-1}$. In particular
$Q_{14}=(1-3u)/2$, so $0\le u\le1/3$, and $V_{22}=u/(2-u)$.

The recursion
\eqref{eq:R} gives $R_1=1/3$, $R_2=(1+u)/(3(2-u))$ and
$R_3=(1+2u-5u^2)/(5(2-u)(1-u))$. From $T_{22}=0$ one obtains
\begin{equation}\label{eq:vv}
          v=\frac{u-2u^2+17u^3-25u^4}{5+3u-14u^2}.
\end{equation}
Substitution into $T_{23}$ using \eqref{eq:R} for $R_4$ gives
\begin{equation}\label{eq:cubic}
 T_{23}=\frac{u(2u-1)(5u-1)(8u-1)C(u)}
 {20(u-2)(u-1)(7u-5)(10u^2-2u-3)},\qquad
 C(u)=10u^3-15u^2+8u-1.
\end{equation}
All displayed denominators are nonzero on $[0,1/3]$.
The remaining issue is whether the cubic can give another law.

\begin{lemma}\label{lem:exception}
If $C(u)=0$ and \eqref{eq:vv} holds, then $T_{24}$ and $T_{33}$
cannot both vanish.
\end{lemma}

\begin{proof}
The rational root test shows $C$ is irreducible. In the number
field defined by $C(u)=0$, \eqref{eq:vv} reduces to
\[
                      v=(175u^2+22u-3)/176.
\]
The tests $T_{24},T_{33}$ are affine in $w$ since all the
$R_i$ they use have $i\le5$. It suffices to show that the
determinant of their coefficient rows is nonzero.

For a short arithmetic check, reduce modulo $37$ at $u=27$,
a root of $C$ in this field. This gives $v=29$.
The recursions \eqref{eq:pascal} and \eqref{eq:R} give
\begin{align*}
 (Z_2,\ldots,Z_7)&=(1,-17,12,9,3,-10),\\
 (R_1,\ldots,R_5)&=(-12,9,-6,9,-14),\\
 (Q_{17},Q_{26},Q_{35},Q_{44})&=(13-w,11+w,-4-w,w).
\end{align*}
In particular all denominators used are invertible in the
residue field. The two tests reduce to $-w-7$ and $9-12w$,
whose coefficient determinant is $18$ modulo $37$. If the determinant
vanished, clearing denominators would give
an integer numerator divisible by the primitive polynomial $C$
over $\mathbb Z$, by Gauss's lemma. It would vanish at $27$
modulo $37$. This proves the claim.
\end{proof}

Thus the only possibilities are $u=0,1/8,1/5$, giving precisely
$V_{22}=0,1/15,1/9$ as in $\co,\un,\yu$.

\subsection{One comparison per even size}

The value of $u$ determines all rows through size five. Compare
with the corresponding classical model. If there is agreement
below size $n\ge6$, the differences in row $n$ alternate
$\delta,-\delta,\delta,\ldots$ by \eqref{eq:pascal}. Symmetry
gives $\delta=0$ at odd sizes. At even sizes put $s=n-2$.
Subtracting the equations $T_{2,s-2}=0$ yields
\[
 \delta\bigl((R_2+R_{s-2})Q_{1,s-1}
            +(R_1+R_{s-1})Q_{2,s-2}\bigr)=0.
\]
Here all factors other than $\delta$ come from smaller sizes.
The first summand is positive by positivity of prescribed
clades and singleton splits. Hence the row agrees in this case
as well. This proves the classification through $N$.

\subsection{Realizing the obstruction at seven leaves}

The cubic is negative at $176/1000$ and positive at $177/1000$.
Choose a root in that interval and take $v=(175u^2+22u-3)/176$.
Directly $0<u^2<v<u/4$. Give $H$ the value $v/u$ with probability
$u^2/v$ and zero otherwise. Conditional on $H$, let $L$ be
uniform on the solutions in $[0,1]$ of $L(1-L)=H$. Then
\[
             Q_{ij}=\E[L^{i-1}(1-L)^{j-1}]
\]
satisfies \eqref{eq:pascal} with $Q_{22}=u$, $Q_{33}=v$.
The event $0<L<1$ has positive probability, so every weight
is positive. Products of the corresponding split probabilities
give full support at every size. Moreover
\[
              \frac1{12}<V_{22}=\frac{u}{2-u}<\frac19.
\]
The law therefore disagrees with every listed family already
on four leaves.

For pairs through size seven the only survivor sizes with more
than one unordered split size are four and five. The comparisons
$T_{22}=T_{23}=0$ suffice, since summing over partitions fixes
the constant of proportionality in \eqref{eq:E}. For triples
the only remaining comparison uses four survivors. Replacing
$2$ by $3$ in the increments and rates defining $A$, the
corresponding $T_{22}$ at this value of $v$ is
\[
 \frac{-3C(u)(85u^3-799u^2+277u+45)}
      {1760(u-2)(u-1)(5u^2-22u+15)}=0.
\]
All larger deletions leave at most three leaves. Thus
Lemma~\ref{lem:roottest} gives every test through seven leaves,
whereas Lemma~\ref{lem:exception} forbids pair elimination at
eight. This finishes the proof of Theorem~\ref{thm:markov}.

\section{Independent children with a common law}\label{sec:children}

The product law and the marked order both have independent
children given the root partition. In each case the children
use a different law from the parent. We first show that
sampling consistency forces the child law to be Markov
branching. We then determine which parent laws it can support.

Suppose there is a sampling-consistent family $q$ such that,
given the partition at the root of a $p$-tree, the subtrees
are independent $q$-trees on their label sets. We allow $p$
and $q$ to differ. Write $v_{ij}$ for the probability under
$p$ of a specified partition into sets $I,J$ of sizes $i,j$.
For $t$ on $I$ and $r$ on $J$ the assumption reads
\begin{equation}\label{eq:children}
             p_{I\cup J}((t,r))=v_{ij}q_I(t)q_J(r).
\end{equation}

\begin{extension}\label{thm:children}
Suppose $p$ is exchangeable and sampling consistent and satisfies
\eqref{eq:children} with a sampling-consistent $q$. For $N\ge8$
the following are equivalent.
\begin{enumerate}
\item The family $p$ satisfies pair elimination through $N$.
\item The family $p$ satisfies group elimination through $N$.
\item The family $p$ agrees through $N$ with one of
$\co,\mk,\un,\prl,\yu$.
\end{enumerate}
The equivalence holds also for the entire family. Each listed
law admits such a representation. The cutoff is sharp even with
full support.
\end{extension}

The difficulty in passing to a finite cutoff is that a test on a
child requires an extra leaf in the parent. At $N=8$ this gives
only the seven-leaf information on $q$, leaving the cubic
possibility of Section~\ref{sec:markov}. We show that even a
different splitting rule at the root cannot accommodate that
possibility.

\subsection{Transferring the test to the children}

First $v_{1,s}>0$ by the comb argument in Section~\ref{sec:root}.
Insert a new leaf into $(t,r)$ and marginalize its position.
Consistency of $p$ and $q$ gives, with $s=i+j$,
\begin{equation}\label{eq:childdown}
 v_{1,s}q_{I\cup J}((t,r))
   =(v_{ij}-v_{i+1,j}-v_{i,j+1})q_I(t)q_J(r).
\end{equation}
The term on the left is the case where the leaf was a root child.
Dividing by $v_{1,s}$ and summing over $t,r$ identifies a splitting
probability $W_{ij}$ for $q$. Thus $q$ is Markov branching and
is exchangeable by recursion from the one-leaf law.

Suppose $p$ passes the pair test through $N$. Let $C$ be the
prescribed pair and denote by $J_q(t)$ the joint probability
under $q$ on $I\cup C$ that $C$ is a clade and the restriction
to $I$ is $t$. Write $R_i$ for its sum over $t$, and similarly
$R_s^p$ for the clade probability under $p$ with $s$ survivors.
Require the survivor under $p$ to be $(t,r)$, where $r$ is one
additional leaf. For $i+3\le N$ the root alternatives give
\[
 v_{i+2,1}J_q(t)+v_{i,3}q_I(t)R_1+v_{2,i+1}W_{i1}q_I(t)
                   =R_{i+1}^p v_{i1}q_I(t).
\]
All terms except the first are fixed multiples of $q_I(t)$ and
$v_{i+2,1}>0$. Hence $J_q(t)=R_i q_I(t)$ by summation.
This proves pair elimination for $q$ through $N-1$.

For the parent we therefore have
\begin{align}
 v_{ij}&=v_{i+1,j}+v_{i,j+1}+v_{1,s}W_{ij}
             &&(s<N),\label{eq:vdown}\\
 J_{ij}&=v_{i+2,j}R_i+v_{i,j+2}R_j+v_{2,s}W_{ij}
         =R_s^p v_{ij} &&(s+2\le N).\label{eq:vjoint}
\end{align}
The first equation follows from \eqref{eq:childdown} and the
second by the same alternatives as in \eqref{eq:E}. Only child
laws through $N-1$ occur.

\subsection{One parent quartet suffices}

\begin{lemma}\label{lem:parent}
For fixed $W$ through $N-1$, the equations \eqref{eq:vdown}
and \eqref{eq:vjoint} determine the parent rule through $N$
from $v_{22}$.
\end{lemma}

\begin{proof}
For the child rule, $W_{1j}\le1/4$ for $j\ge3$ and
$W_{2j}\le1/5$ for $j\ge2$. Indeed split probabilities decrease
weakly in either argument by \eqref{eq:pascal}. Use
$W_{13}=(1/2-u)/(2-u)$ and $W_{22}=u/(2-u)$ for
$0\le u\le1/3$. Also $R_1=1/3$.

Suppose two rules agree below $n$, and let $d_i$ be the difference
at $(i,n-i)$. Then
\[
              d_{i+1}+d_i=-W_{i,n-1-i}d_1 .
\]
Agreement through four leaves follows from symmetry, normalization
and the given $v_{22}$. If $d_1>0$ for $n\ge5$ then
$d_2\le-d_1$ and $d_3=-d_2-W_{2,n-3}d_1>0$.
At $n=5$ this contradicts symmetry. For $n\ge6$ one has
$d_4<0$. At $(1,n-3)$ the difference in $J$ is
\[
  d_3/3+d_1R_{n-3}+d_2 W_{1,n-3}
       \ \ge\ -d_2/12-d_1/15+d_1R_{n-3}>0.
\]
At $(2,n-4)$ it is
$d_4R_2+d_2R_{n-4}+d_2W_{2,n-4}<0$.
These opposite signs contradict \eqref{eq:vjoint}, since the
common row $n-2$ is nonnegative and its singleton entry positive.
Interchanging the rules excludes $d_1<0$, so the rows agree.
\end{proof}

\subsection{The possible parent quartets}

Let $Q$ be the Pascal weights of $q$. Through seven leaves,
Section~\ref{sec:markov} allows the classical values of $u=Q_{22}$ and
the exceptional root of $C$. In each
classical case the propagation argument there gives agreement of
$q$ with the corresponding classical family through $N-1$.
Write $x=v_{22}$, $y=v_{33}$ and $z=v_{44}$, and put
\[
 K_{ij}=J_{ij}v_{1,i+j-1}-J_{1,i+j-1}v_{ij},\qquad
 (A,B,F,G)=(K_{22},K_{23},K_{24},K_{33}).
\]
All must vanish.

The classical and exceptional cases use the same row
calculation. Start with $v_{11}=1$.
At total size $n$ start $f_1=v_{1,n-1}$ as an unknown and form
\[
      f_{i+1}=v_{i,n-1-i}-f_i-W_{i,n-1-i}f_1,\qquad
      f_i=v_{i,n-i}.
\]
At $n=2k$ fix $f_k$ at its specified value $x,y$ or $z$.
At $n=2k+1$ impose $f_{k+1}=f_k$. This solves a linear equation
for $f_1$ at each step. Substitute in \eqref{eq:vjoint}, using
\eqref{eq:R} for $R_i$. The expressions $A,B$ are affine in $y$.
The table gives their resultant in $y$, up to a nonzero constant.
\[
\begin{array}{c|l|l}
 \text{Child law}&\operatorname{Res}_y(A,B)&
     \text{Admissible }x\\ \hline
 \co & x(15x-1)(35x+13)&0,\ 1/15\\
 \un &(12x-1)(15x-1)(60x+7)&1/12,\ 1/15\\
 \yu &(9x-1)^2(45x-1)&1/9
\end{array}
\]
For instance, for Yule children $R_i=2/(3(i+1))$ and
\begin{align*}
 -1512A&=162x^2-180xy-99x+220y+5,\\
 -100800B&=5265x^2-9000xy-2322x+5000y+113 .
\end{align*}
Here $x=1/45$ would force $y=-1/75$.
Each admissible value occurs in a known example. In table order
the parent laws are $\co,\mk$ for comb children, $\prl,\un$ for
uniform children, and $\yu$ for Yule children. Lemma~\ref{lem:parent}
identifies each parent through $N$.

\subsection{Ruling out an exceptional child}

Work in the cubic field of Lemma~\ref{lem:exception}. We give
a short certificate that the equations $A=B=F=G=0$ have no
simultaneous solution. Each expression has total degree at most
two in $x,y,z$. The polynomials $F,G$ are affine in $z$.
Write $A=A_1y+A_0$, $B=B_1y+B_0$ and
$F=F_1z+F_0$, $G=G_1z+G_0$. Form
\[
 E=A_1 B_0-B_1 A_0,\qquad H=F_1 G_0-G_1 F_0,\qquad
 K=\sum_{i=0}^3 [y^i]H\,(-A_0)^i A_1^{3-i},
\]
where $[y^i]H$ is the coefficient of $y^i$.
At a simultaneous solution $E=H=K=0$, including when $A_1=0$,
since $-A_0=A_1y$. Thus $E,K$ must have a common root in $x$.

Reduce the calculation at $u=27$ modulo $37$ as before.
The successive child split rows, stopping at the middle, are
\[
 (1),\quad(-12),\quad(-13,-7),\quad(12,-17),\quad
 (-2,1,-15),\quad(5,3,-7).
\]
Using these rows and the $R_i$ in Lemma~\ref{lem:exception}
in the row calculation gives
\begin{align*}
 A&=16x^2+16xy-18x+17y-4,\\
 B&=-5x^2-7xy-11x-4y-8,\\
 F&=-11x^2+9xy+15xz+5x-7y^2-13y-3z+1,\\
 G&=8x^2-11xy-15xz+11x-18y^2-3yz-17y-5z+11 .
\end{align*}
For $n=3,\ldots,8$ the coefficients of $f_1$ in the middle
equations are $-3,11,-17,-7,-18,4$ respectively, using
$f_{k+1}-f_k$ at odd sizes. Thus every division in the
row calculation is valid in this reduction. We obtain
\begin{align*}
 E&=-5x^3+10x^2-8x-4,\\
 K&=-5x^6+5x^5+x^4+17x^3-15x^2-18x+1.
\end{align*}
Dividing $K$ by $E$ and continuing the Euclidean algorithm gives
remainders $15x^2-16x+9$, $8-14x$, $4$. Hence the resultant
is nonzero in the residue field. The degrees three and six are
the respective upper bounds before reduction, so the resultant
in the cubic field is nonzero too. This excludes the exceptional
case.

Agreement through $N$ with any listed example implies all group
tests through $N$. If the pair tests hold at every size, a single
example agrees at all sizes, since the list is finite.
The full-support witness in Theorem~\ref{thm:markov} uses its own
law for the children and proves sharpness. This completes the
proof of Theorem~\ref{thm:children}.

\section{Choosing a law at random}\label{sec:mix}

Drawing a single law for the whole tree preserves sampling
consistency. Conditioning on a cherry can nevertheless change
the mixing probabilities. The change is detectable if the
cherry probability and some event on the survivors have
nonzero covariance across the component laws.

\begin{extension}\label{thm:mixture}
Choose a law from $\co,\mk,\un,\prl,\yu$ with fixed mixing
probabilities and draw the entire tree from that law. The
mixture satisfies pair elimination through seven leaves if
and only if one mixing probability is one. In that case it
satisfies group elimination.
\end{extension}

\begin{proof}
For each component let $r$ be the probability of a fixed cherry
in a six-leaf tree and $b$ the probability of a specified
balanced quartet on the remaining labels. The formulas above
give
\[
\begin{array}{c|ccccc}
 &\co&\mk&\un&\prl&\yu\\ \hline
 r&1/15&2/21&1/9&7/60&2/15\\
 b&0&1/15&1/15&1/12&1/9 .
\end{array}
\]
Since each component satisfies elimination, the joint probability
under the mixture is $\E[rb]$, with expectation over the component.
The test requires $\Cov(r,b)=0$. For an independent copy $(r',b')$,
\[
       2\Cov(r,b)=\E[(r-r')(b-b')].
\]
Each product is nonnegative. Distinct components give a strictly
positive product except for $\mk,\un$. Thus the only possible
nontrivial mixture uses these two laws.

At seven leaves the cherry probabilities for $\mk,\un$ are
$1/14,1/11$, respectively. Use the labelled giraffe on the
remaining leaves. Its probabilities are $0,1/105$, giving a
strictly positive covariance for every nontrivial mixture.
The converse follows from the component laws.
\end{proof}

The last test is needed. The laws $\mk,\un$ agree on every tree
through four leaves by exchangeability and the balanced quartet
probability. A nonsingleton deletion through size six leaves at
most four survivors, and singleton deletion follows by consistency.
Thus every mixture of these laws passes all tests through size six.

\section{What can be observed inside the deleted clade?}\label{sec:projection}

Drop the branching assumptions. Group elimination specifies
the outside law given a clade, but what if we also know how
the clade splits? We recover the law under this extra
conditioning by first locating the common ancestor of a
smaller prescribed set.

For nonempty
$A\subseteq X$ write $L(A)$ for the least clade of $T_X$ containing
$A$. This is the descendant set of the most recent common ancestor
of $A$.

\begin{lemma}\label{lem:project}
Suppose $p$ is sampling consistent and $A$ passes the elimination
test on every subset of $X$ properly containing $A$. If
$A\subseteq C\subsetneq X$ and $\varnothing\ne S\subseteq X\setminus C$,
then for every event $F$ on $\calT_S$,
\[
  \Pp\{L(A)=C,\ \res{T_X}{S}\in F\}=\Pp\{L(A)=C\}p_S(F).
\]
\end{lemma}

\begin{proof}
For $A\subseteq D\subseteq C$, the event $L(A)\subseteq D$
is the event that $A$ is a clade after restriction to
$A\cup(X\setminus D)$. This follows directly by taking the
nonempty intersections defining restriction. On that sample
elimination of $A$ and further restriction to $S$ give the
factorization for $L(A)\subseteq D$. Subtract the corresponding
identities for exact values of $L(A)$ properly contained in $D$,
inducting from $D=A$ to $D=C$.
\end{proof}

\begin{extension}\label{thm:split}
Under group elimination, prescribing both child sets of the
deleted clade leaves the law on the complement unchanged whenever
the conditioning event has positive probability.
\end{extension}

\begin{proof}
Fix $C\subsetneq X$. For $\varnothing\ne U\subsetneq C$ let
$E_U$ denote the event that $C$ is a clade with children
$U,C\setminus U$. For each $\varnothing\ne A\subsetneq C$,
\[
  \one_{\{C\in\cl(T_X)\}}-\one_{\{L(A)=C\}}
       =\sum_{A\subseteq U\subsetneq C}\one_{E_U}.
\]
Indeed if $A$ fails to span the clade it lies in a unique child.
By elimination and Lemma~\ref{lem:project}, the expectation of
the left side times any exterior event indicator factors as the
product of expectations. Descending induction on $|A|$ isolates
$E_A$ on the right and proves the same factorization for it.
\end{proof}

\subsection{Why even group sizes suffice}

For an odd number of leaves, the events that proper subsets
span the clade determine its indicator by an alternating sum.
This lets us recover an untested deletion size from smaller ones.

\begin{extension}\label{thm:even}
For exchangeable sampling-consistent families, group elimination
is equivalent to elimination of all even-sized clades. In
particular pair elimination implies elimination of triples.
These implications hold through any fixed sample size.
\end{extension}

\begin{proof}
Induct on $|C|$. Singletons follow by consistency. For odd
$|C|\ge3$, consider the identity
\begin{equation}\label{eq:odd}
 \sum_{\varnothing\ne A\subsetneq C}
       (-1)^{|A|}\one_{\{L(A)=C\}}=2\one_{\{C\in\cl(T_X)\}}.
\end{equation}
If $C$ is a clade, the sets spanning it meet both children.
Allowing $A=C$ gives the product of the alternating sums over
nonempty subsets of the two children, namely $(-1)(-1)=1$.
Removing $C$ adds one. If $C$ is absent both sides vanish.
By induction Lemma~\ref{lem:project} applies to each term on
the left, with $S=X\setminus C$. This proves the requisite
factorization on the right. Positivity follows from the comb
argument. For triples only the singleton and pair tests enter.
\end{proof}

\section{Where the finite tests separate}\label{sec:finite}

The equivalence of pair and group tests in
Theorem~\ref{thm:children} depends on the structural hypothesis.
In the unrestricted class the first possible discrepancy occurs
on the same sample size as that theorem's cutoff.

\begin{extension}\label{thm:finite}
For exchangeable sampling-consistent laws, pair and group
elimination through $N$ are equivalent when $N\le7$.
There exists an exchangeable sampling-consistent family with
full support which agrees with $\yu$ through seven leaves,
passes pair elimination through eight and fails elimination of
a prescribed four-leaf clade on eight leaves.
\end{extension}

The first assertion follows from Theorem~\ref{thm:even}. Groups
of size at least four leave at most three survivors. On such a
set there is only one unlabelled shape, so exchangeability forces
the conditional law by invariance under permutations of the
survivors. Positivity holds by Section~\ref{sec:root}.

To construct the example, we perturb the shape distribution at
size eight. The perturbed law must
extend consistently to all sample sizes. Hollering and Sullivant
\cite[\S\S3.2 and~6]{HS} describe the convex set of extendible
distributions using limits of multinomial models. We use a
local property at the Yule distribution.

\begin{extension}\label{thm:interior}
Let $m\ge1$. For every exchangeable signed mass $h$ of total
zero on $m$-leaf cladograms and every sufficiently small
$|\epsilon|$, the law $\yu_m+\epsilon h$ extends to an
exchangeable sampling-consistent family with full support.
\end{extension}

\subsection{A signed allocation}

\begin{proof}[Proof of Theorem~\ref{thm:interior}]
A signed family will satisfy the restriction identities of
sampling consistency, and its total mass will be independent of
the sample size. We extend the uniform labelling of each $m$-leaf
shape $T$ to a signed family $F^T$ of mass one with
\[
                 |F^T_X(t)|\le K_T\yu_X(t)
\]
for a constant independent of $X$. This suffices. Every
exchangeable signed mass $h$ is a linear combination of these
uniform labellings. The corresponding combination $H$ of the
extensions has total zero and $|H_X(t)|\le K\yu_X(t)$. Hence
$\yu+\epsilon H$ works whenever $|\epsilon|K<1$.

For one leaf take the Yule family. For a fork choose an order
of the children and let $a,b$ be their sizes. Assign a particular
ordered partition of a sample into parts of sizes $i,j$ signed
mass $w_{ij}$, allowing empty parts. We require
\begin{align*}
 w_{ij}&=w_{i+1,j}+w_{i,j+1},&
 |w_{ij}|&\le M u_{ij},\qquad u_{ij}=\frac{i!j!}{(i+j+1)!},\\
 w_{i,m-i}&=\one_{\{i=a\}}/\tbinom ma,& m&=a+b.
\end{align*}
The first equation gives consistency. Summing over partitions
at size $m$ gives $w_{00}=1$.

For existence, each shifted array $u_{i+d,j}$, $d\ge0$, satisfies
the recursion and is bounded by $u_{ij}$. On the row $i+j=m$,
\[
          (m+d+2)u_{i+d+1,j}=(i+d+1)u_{i+d,j}.
\]
Thus the ratios $u_{i+d,j}/u_{ij}$ for $0\le d\le m$ are
polynomials of successive degrees with nonzero leading
coefficients. Interpolation at $i=0,\ldots,m$ gives a linear
combination of the shifted arrays with the prescribed row.

Given a partition, put the signed extensions for the child
shapes on their respective parts, taking the product of the
masses. The empty part has mass one. Join the trees, suppressing
the root if a part is empty.
Restriction commutes with this construction, since a child
disappearing under restriction contributes total mass one.
At size $m$ only the prescribed sizes occur. The choice of the
first part is uniform, giving a uniform labelling of the shape.

It remains to check domination. With $u$ in place of $w$ and
Yule families for the children, the construction gives $\yu$.
Indeed, when $n=i+j\ge2$ the probability of an empty part is
$2/(n+1)$, and for $i,j>0$,
\[
        2u_{ij}=\left(1-\frac2{n+1}\right)Y(i,j).
\]
This is precisely the Yule splitting rule~\eqref{eq:Y}. Termwise absolute values therefore
give the desired bound with $K_T=M K_{\rm left}K_{\rm right}$,
taking child constants at least one.
\end{proof}

\subsection{A direction invisible to cherry deletion}

Identify each unlabelled shape with its uniform labelling.
Let $\mathcal D_k$ send a shape to the sum of the surviving shapes over
its $k$-leaf proper clades, counted with multiplicities. For a
specified group of size $k$ the joint mass of the clade and the
surviving shape is $\mathcal D_k/\binom nk$, by uniform labelling. Given the surviving shape, permutations of its labels fixing
the prescribed group preserve the joint mass. The labelled
survivors of that shape are therefore equiprobable.
For a fork $(A,B)$ compute linearly by
\[
 \mathcal D_k(A,B)=(\mathcal D_k A,B)+(A,\mathcal D_k B)
           +\one_{\{|A|=k\}}B+\one_{\{|B|=k\}}A ,
\]
where $|A|$ is the number of leaves. The deletion operator is
zero on a leaf.

Write $C_i$ for the $i$-leaf comb, $B=(C_2,C_2)$ and
$LT=(C_1,T)$, $MT=(C_2,T)$, $NT=(C_3,T)$. Take the signed mass
\begin{align*}
 h={}&2L^4B-4LMLB-2LM^2C_3+4LNB-4MC_6+2MLMC_3\\
    &{}+10M^2C_4-M^2B-8MNC_3+4NMC_3-2(C_4,B)-(B,B).
\end{align*}
Its coefficients sum to zero. The fork recursion gives
\[
                  \mathcal D_1h=0,\qquad \mathcal D_2h=0,\qquad \mathcal D_4h=B .
\]
For example $\mathcal D_4(L^4B)=C_4$, $\mathcal D_4(M^2B)=B$ and
$\mathcal D_4(B,B)=2B$. The $C_4$ coefficient is $2-4+4-2=0$
and the $B$ coefficient is $-4+10-1-2-2=1$.

Apply Theorem~\ref{thm:interior} at $m=8$ with $\epsilon>0$
sufficiently small. The first identity fixes the seven-leaf law
and hence all smaller laws. The second leaves the entire joint
mass for any specified cherry unchanged. The last adds
$\epsilon/\binom84$ to the probability of the specified clade,
all of it on survivors of balanced shape. Under $\yu_4$ the
probability of this shape is $1/3$, so the conditional survivor
law changes. This proves Theorem~\ref{thm:finite}.

\section{Growth and fluctuations of the number of cherries}\label{sec:growth}

A tree outside the bicomb class can have few cherries. Can
the mean stay bounded as the sample grows? We use pair
elimination twice, first to bound fluctuations by the change
in the mean, then to find a clade whose removal is likely
to cost a cherry.

Throughout this section assume exchangeability, sampling consistency
and pair elimination. Write $X_n$ for the number of cherries in
an $n$-leaf tree and $\mu_n=\E X_n$. For a fixed tree $t$ write
$X(t)$ for its cherry count. The probability $g$ refers to the
specified labelled giraffe \eqref{eq:giraffe}.

\begin{extension}\label{thm:tails}
For $n\ge3$, nonnegative integers $a,j$ and $\theta\ge0$,
\begin{align*}
 \Pp\{X_n\ge a+j\}&\le\theta^j
       &&\text{if }a\ge1,\ \mu_n\le\theta a,\\
 \Pp\{X_n\le a\}&\le\theta^j
       &&\text{if }a+j\le\theta\mu_n.
\end{align*}
\end{extension}

\begin{extension}\label{thm:variance}
For $1\le m$ and $3m\le n$,
\[
                 \Var X_n\le6(\mu_n-\mu_m).
\]
\end{extension}

\begin{extension}\label{thm:growth}
If $g>0$, $n\ge8$, $m\ge1$ and $4m\le ng$, then
\[
                    \mu_n\ge\mu_m+g/28.
\]
Thus for any integer $D\ge8$ with $Dg\ge4$,
$\mu_n\ge (g/28)\lfloor\log_D n\rfloor$.
The sequence $(\mu_n)$ is bounded if and only if the family is
$\co$ or $\mk$.
\end{extension}

\begin{extension}\label{thm:range}
If $g>0$, then for every $n\ge2$ the support of $X_n$ is exactly
$\{1,\ldots,\lfloor n/2\rfloor\}$.
\end{extension}

\subsection{The effect of deleting a cherry}

In a fixed $n$-leaf tree $t$, let $\mathcal H(t)$ be its set of
cherries and let $t-C$ denote restriction off $C$.
Deleting a leaf cannot increase the number of cherries. Indeed
it either breaks a cherry or leaves all cherries intact, and a
new cherry can appear only in the former case, when the remaining
leaf acquires a leaf sibling. The change is at most one. Thus
$\mu_n$ is nondecreasing. Deleting a proper clade loses the
cherries in that clade and can create at most one new cherry,
since only the parent of the deleted clade is suppressed. In
particular, for $C\in\mathcal H(t)$ and $n\ge3$,
\[
                  \delta_C=X(t)-X(t-C)\in\{0,1\}.
\]

Pair elimination gives, for every function $f$,
\begin{equation}\label{eq:sumcherry}
  \E\sum_{C\in\mathcal H(T_X)} f(X(T_X-C))
                      =\mu_n\E f(X_{n-2}).
\end{equation}
Indeed, expand the left side over all prescribed pairs, each with
its own clade indicator. There is no division by the random
number of cherries.

Write $U_n(k)=\Pp\{X_n\ge k\}$ and $L_n(k)=\Pp\{X_n\le k\}$.
If $X_n\ge k+1$ every cherry deletion leaves at least $k$
cherries. Conversely a remainder with at most $k$ implies at
most $k+1$ originally. From \eqref{eq:sumcherry} and monotonicity
under restriction,
\begin{align*}
 (k+1)U_n(k+1)&\le\mu_n U_{n-2}(k)\le\mu_n U_n(k),\\
 \mu_n L_n(k)&\le\mu_n L_{n-2}(k)\le(k+1)L_n(k+1).
\end{align*}
Since $\mu_n\ge1$ for $n\ge3$, iteration from $a$ to $a+j$ proves Theorem~\ref{thm:tails}.

\subsection{Bounding the loss by disjoint samples}

Taking $f(x)=x$ in \eqref{eq:sumcherry} gives
\begin{equation}\label{eq:varloss}
 \E\sum_{C\in\mathcal H(T_X)}\delta_C
        =\E X_n^2-\mu_n\mu_{n-2}\ge\Var X_n.
\end{equation}
We bound the loss in a fixed tree by comparison with restrictions.

\begin{lemma}\label{lem:loss}
For every nonempty sample $S$ from a tree $t$ on at least
three leaves,
\[
 \sum_{\substack{C\in\mathcal H(t)\\C\cap S=\varnothing}}
       \delta_C\le2\bigl(X(t)-X(\res tS)\bigr).
\]
\end{lemma}

\begin{proof}
Give each original cherry weight two, reduced by $\delta_C$ if
it misses $S$. For each cherry of the restriction take the least
original clade containing its two leaves. Its intersection with
$S$ consists of just those leaves. These clades are disjoint
since any two intersecting clades would be nested.

Each selected clade contains original cherries of total weight
at least two. This is immediate if it contains at least two
cherries or a cherry meeting $S$. In the remaining case its
only cherry $C$ misses $S$. Deleting $C$ leaves both sampled
leaves there, so the surviving subtree has a cherry. All cherries
outside that clade persist. Hence $\delta_C=0$. Summing the
weights over the disjoint clades proves the inequality.
\end{proof}

Take three disjoint samples of size $m$. Every cherry misses
at least one sample. Add Lemma~\ref{lem:loss} over the samples
and take expectations. The right side has mean
$6(\mu_n-\mu_m)$, proving Theorem~\ref{thm:variance} by
\eqref{eq:varloss}.

\subsection{A least clade with room outside}

Fix the labels $1,2,3,4$ in the $n$-leaf sample and put
$C=L(\{1,3\})$. Let $B$ be the event that at least $m$ leaves
lie outside $C$, and let $A\subseteq B$ require in addition
that both children of $C$ be nonsingletons.

Count the labels $y$ outside the fixed quartet for which the
restriction to the quartet and $y$ is $(y,((1,2),(3,4)))$.
The mean count is $(n-4)g$. Each such $y$ lies outside $C$,
and the two children of $C$ separate the pairs $\{1,2\}$ and
$\{3,4\}$. Hence the count is at most $m+n\one_A$.
For $n\ge8$ and $4m\le ng$ this implies
\begin{equation}\label{eq:ample}
                    \Pp(A)\ge g/4.
\end{equation}

On $B$, restricting off $C$ loses at least one cherry if $A$
occurs, since each child then contains a cherry and suppression
can create at most one. Thus
$X_n\ge X(T_X-C)+\one_A$ on $B$.
By Lemma~\ref{lem:project} for the pair $\{1,3\}$, given the
value of $C$ on $B$ the mean exterior count is $\mu_{n-|C|}$,
which is at least $\mu_m$. We use this conditional law on $B$
without conditioning further on the shape inside $C$. Therefore
\begin{equation}\label{eq:cov}
 \Pp(A)\le\E[\one_B(X_n-\mu_m)]
     =\Cov(\one_B,X_n)+\Pp(B)(\mu_n-\mu_m).
\end{equation}
For an integer-valued variable $Z$ and an indicator $I$,
$\Cov(I,Z)\le\Var Z$. Indeed, with an independent copy $(I',Z')$,
$(I-I')(Z-Z')\le(Z-Z')^2$ pointwise. Apply this to
\eqref{eq:cov} and use Theorem~\ref{thm:variance}, noting that
$4m\le ng$ implies $3m\le n$. We obtain
\[
           g/4\le\Pp(A)\le7(\mu_n-\mu_m).
\]
Iteration along the powers of $D$ gives the logarithmic bound.
If the means are bounded then $g=0$, so Lemma~\ref{lem:giraffe}
and Theorem~\ref{thm:bicomb} give $\co$ or $\mk$. Both have at
most two cherries. This proves Theorem~\ref{thm:growth}.

\subsection{Every feasible count}

Assume $g>0$ and $1\le k\le\lfloor n/2\rfloor$. By unboundedness
of the mean, some tree of positive probability on at least
$2^{n-1}$ leaves has at least $k$ cherries. It contains an
$n$-leaf comb restriction and an $n$-leaf restriction retaining
both leaves of each of $k$ cherries. Pass from the first sample
to the second by exchanging one label at a time. Consecutive
samples have a common restriction of size $n-1$, and adding a
leaf increases the count by zero or one. Thus some sample has
exactly $k$ cherries. By consistency and exchangeability this
count has positive probability on any $n$ labels. Every binary
tree with at least two leaves has a cherry, and distinct cherries
are disjoint. These are the required converse bounds, proving
Theorem~\ref{thm:range}.

\section{Discussion}\label{sec:discussion}

\subsection{Mathematical implications and limitations}

Deleting a clade and descending into a root subtree give
different ways to obtain a smaller tree. Under $\prl$, the
first operation preserves the root weighting and the second
gives a uniform tree. Under $\mk$, the surviving order with its marker
is still uniform, whereas a root child is a comb. These examples explain why the recursive
hypothesis in Theorem~\ref{thm:markov} matters even when
both root subtrees are conditionally independent.

The cutoff at eight leaves has two different meanings.
Under~\eqref{eq:children}, passing the pair tests through
eight forces agreement through eight with one of the laws
in Theorem~\ref{thm:children}. In the unrestricted class this
is precisely the first size at which the same tests can
miss a biased deletion. The perturbation in
Theorem~\ref{thm:finite} extends to all sizes as a sampling-consistent
family. Its pair tests are guaranteed only through eight.

\subsection{Open questions and promising directions}

Do $\co,\mk,\un,\prl,\yu$ exhaust the exchangeable families
with group elimination? A further solution would have to
violate~\eqref{eq:children} and have unbounded mean cherry
count. Theorem~\ref{thm:mixture} rules out mixing the listed
laws. In each example, conditional on the prescribed set
forming a clade, its entire interior is independent of the
exterior.
Theorem~\ref{thm:split} gives this independence for its first
split. A possible route to a classification is to determine
what information about the next split can be recovered by
the same projection argument.

Does pair elimination at every size imply group elimination?
For even $|C|$ the proper-subset sum in~\eqref{eq:odd}
vanishes identically. Thus the argument for triples gives
no test for a four-leaf group. The finite separation suggests
looking for constraints from pair tests on larger samples
that persist after those extra labels are deleted.

If $g>0$, must the mean cherry count grow linearly? It does
for the examples with $g>0$, by multiplying their pair clade
probabilities by $\binom n2$. Theorem~\ref{thm:growth}
gives a logarithmic lower bound. Theorem~\ref{thm:variance}
relates the increase of the mean to fluctuations in the
count. A lower bound on those fluctuations could narrow
the gap.

\subsection{AI usage}

Generative AI contributed extensively to the literature
search, the construction of the counterexamples, the
classification and growth arguments, the exposition,
the Lean formalization and the computational tests.
Separate automated reviews examined the arguments and
their correspondence with the formal statements. No
human verification of the proofs is claimed.

\subsection{Lean formalization}

The Lean~4 library \texttt{Bicomb}~\cite{leanB} represents
a cladogram by its clades on a finite set of natural numbers.
Restriction acts by intersection, and exchangeability by
relabelling. The elimination test requires a positive clade
probability and a joint mass identity for each labelled tree
on the complement. The declaration
\texttt{product\_counterexample} proves the main theorem.

The library proves the marked-order construction, the
classifications and sharp cutoffs, the projection identities,
the signed extension and finite separation results, and the
bounds on cherries. For Theorem~\ref{thm:growth} it gives
the bound for integers $k$ with $D^k\le n$. The text converts
this into a bound with a logarithm.

The library \texttt{GroupElimination}~\cite{leanG} treats
the splitting recursion and finite algebra of
Section~\ref{sec:markov}. The tree library constructs labelled
laws from the splitting weights and relates their conditional
probabilities to these tests. The formal exclusions of the
exceptional cubic use polynomial identities with rational
coefficients. The modular certificates and continuous
sampling interpretations lie outside Lean. The Hexagon
source archive contains the correspondence between results
and declarations and build instructions in \texttt{anc/README.md}.

\end{document}